\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref}

\definecolor{PaperBlue}{HTML}{1F4E79}
\definecolor{PaperGray}{HTML}{4B5563}
\hypersetup{
  colorlinks=true,
  linkcolor=PaperBlue,
  citecolor=PaperBlue,
  urlcolor=PaperBlue,
  pdftitle={A Universal Laurent Groebner Basis for the Positive Tropical Grassmannian},
  pdfauthor={Adam Guetz},
  pdfsubject={Positive tropical Grassmannians, Laurent initial ideals, and cluster mutations},
  pdfkeywords={positive tropical Grassmannian, Pluecker ideal, Laurent Groebner basis, complete intersection, weak separation}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Trop}{\operatorname{Trop}}
\newcommand{\Dr}{\operatorname{Dr}}
\newcommand{\inw}{\operatorname{in}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\cP}{\mathcal P}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\cW}{\mathcal W}
\newcommand{\relint}{\operatorname{relint}}

\setlist[itemize]{leftmargin=1.5em,itemsep=0.25em,topsep=0.35em}
\setlist[enumerate]{leftmargin=1.8em,itemsep=0.25em,topsep=0.35em}
\title{\textbf{A Universal Laurent Gr\"obner Basis for the Positive Tropical Grassmannian}}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 15, 2026}

\begin{document}
\maketitle

\begin{abstract}
Fix $2\le k\le n-2$ and invert every Pl\"ucker variable. We construct one fixed list of $\binom nk-k(n-k)-1$
three-term square-move Pl\"ucker quadrics whose weighted initial forms generate the full Laurent initial ideal of
the Pl\"ucker ideal at \emph{every} weight of $\Trop^+\Gr(k,n)$, boundary faces and the origin included. The positive tropical hypersurfaces of the same list cut out $\Trop^+\Gr(k,n)$, lower-dimensional cones included, and no member can be omitted. Consequently every
positive Laurent initial degeneration is a smooth, geometrically integral complete intersection. It is a torus,
even abstractly over an algebraic closure, exactly when all the fixed initial forms are binomials, that is, when no
short Pl\"ucker relation has three tied terms: such a tie in $XU=A+B$ would make $A/B$ and $1+A/B$ nonconstant units differing by one, a pair that cannot exist on a torus. From a rectangular seed, each remaining Pl\"ucker variable enters by a square
move among variables already available. This order makes every initial form an elimination equation, even at a
tie, and gives an algorithm, polynomial in the number of Pl\"ucker variables, that compiles the list without
traversing the mutation graph. The list is not claimed to be an ordinary tropical basis, nor a universal basis over
arbitrary weights or monomial orders. An independent final section carries the construction to chirotopes: for a
uniform realizable chirotope, a seed of $k(n-k)+1$ Pl\"ucker coordinates whose signed closure reaches every
coordinate gives equality of the chirotropical Dressian and Grassmannian, and the relations that first release
each coordinate then generate every Laurent initial ideal on that support. In rank three this equality was
conjectured by Cachazo, Early and Zhang and proved by Antolini and Early for six, seven and eight elements. Among the
$4{,}381$ uniform realizable rank-three classes on nine elements, an exact search finds such seeds for $1{,}271$, giving the
equality for each; for the other $3{,}110$ it rules out such seeds, which leaves the equality open there. The
census data and checking scripts accompany the paper.
\end{abstract}

\section{Introduction and main theorem}\label{sec:introduction}

Two facts make the positive tropical Grassmannian accessible.  Its support
is cut out by the signed three-term Pl\"ucker relations
\citep{SpeyerWilliamsPositiveDressian2020,ArkaniHamedLamSpradlin2021}, and
Pl\"ucker clusters are the maximal weakly separated collections, which are
connected by square moves \citep{Scott2006,OhPostnikovSpeyer2015}.  We turn
that connectedness into a direct closure compiler for a fixed irredundant
subset of the three-term relations.  The subset already cuts out the positive
tropical support, and at every weight of that support its initial forms
generate the \emph{scheme-theoretic} Laurent initial ideal, that is, the
initial ideal with every Pl\"ucker coordinate inverted.  This uniform theorem,
Theorem~\ref{thm:main}, is the main result; the finite census of
Appendix~\ref{sec:signed-extension} belongs to a separate signed criterion.

\paragraph{The known chart and the fixed generators.}
At the level of the tropical support the chart is not new.
\citet[Theorem~4.1 and Proposition~2.5]{SpeyerWilliams2005} parametrize
$\Trop^+\Gr(k,n)$ modulo lineality piecewise linearly;
\citet[Proposition~3.15]{SpeyerWilliamsPositiveDressian2020}, building on
\citet[Corollary~3.5]{SpeyerWilliams2005}, show that such a parametrization
and the tropical coordinates of one cluster are mutually inverse; and
\citet[Theorem~7.3 and Corollary~7.4]{ArkaniHamedLamSpradlin2021} give the
chart for every positroid cluster, by iterated three-term substitutions.
\citet[Example~2.6]{BrandenburgLohoSinn2024} record the complete three-term
family as positive-tropical generators.  These results describe the support
and its charts.  What we believe is new is scheme-theoretic: a fixed
irredundant list of original Pl\"ucker quadrics, uniform in $(k,n)$, whose
initials generate the full Laurent initial ideal, with every Pl\"ucker
coordinate inverted, at every positive weight, boundary weights included.

Fix integers $2\le k\le n-2$ and set
\begin{equation}\label{eq:ND}
 \begin{aligned}
  \cP_{k,n}&=\binom{[n]}k,&
  N=N_{k,n}&=\binom nk,&
  D=D_{k,n}&=k(n-k)+1,\\
  R=R_{k,n}&=\binom{n}{k-2}\binom{n-k+2}{4}.&&&
 \end{aligned}
\end{equation}
Write
\[
 S=S_{k,n}=\QQ[p_I^{\pm1}:I\in\cP_{k,n}]
\]
and let $I_{k,n}$ denote the Pl\"ucker ideal, extended to $S$ when no
ambiguity can result.  All weighted initials use the minimum convention.
The rest of the paper proves the following theorem and draws its
consequences.

\begin{theorem}[Fixed positive generators and universal Laurent weight basis]\label{thm:main}
There is a fixed ordered list $\cE_{k,n}$ of exactly $N-D$ original
three-term square-move Pl\"ucker quadrics, depending only on $(k,n)$ and not
on a weight.  After ordering the nonseed variables by first introduction,
write its members as
\[
 F_j=x_ju_j-A_j-B_j,
 \qquad 1\le j\le N-D,
\]
where $u_j,A_j,B_j$ use only seed variables and earlier $x_i$.  Then:
\begin{enumerate}[label=(\alph*)]
\item the fixed positive tropical equations cut out the complete positive
  tropical Grassmannian:
  \begin{equation}\label{eq:fixed-positive-generators}
  \Trop^+\Gr(k,n)=
  \left\{w\in\RR^N:
  w(x_j)+w(u_j)=\min\{w(A_j),w(B_j)\}\text{ for every }j\right\};
  \end{equation}
  moreover, this fixed list is irredundant as a set of positive-tropical
  generators;
\item projection to the $D$ seed coordinates is a piecewise
  integral-linear homeomorphism, with inverse defined chronologically by
  \begin{equation}\label{eq:tropical-recurrence}
    w(x_j)=\min\{w(A_j),w(B_j)\}-w(u_j);
  \end{equation}
  it is equivariant for Pl\"ucker lineality and descends to a chart of
  dimension $(k-1)(n-k-1)$ after quotienting the full lineality space;
\item for every $w\in\Trop^+\Gr(k,n)$ one has
  \begin{equation}\label{eq:main-equality}
   \inw_w(I_{k,n}S)
   =\big\langle\inw_w(F):F\in\cE_{k,n}\big\rangle,
  \end{equation}
  and every fixed initial is a chronological equation
  \[
    x_j u_j-A_j,\qquad x_j u_j-B_j,
    \qquad\text{or}\qquad x_j u_j-A_j-B_j,
  \]
\item the quotient in \eqref{eq:main-equality} is an iterated localization
  of a Laurent polynomial ring in $D$ variables;
\item $\Spec(S/\inw_w(I_{k,n}S))$ is a smooth geometrically integral
  complete intersection of dimension $D$ in the ambient Pl\"ucker torus;
  and
\item if the $N-D$ fixed initials are all binomial, then their exponent
  rows generate a primitive rank-$(N-D)$ lattice and the degeneration is a
  connected $D$-dimensional complete-intersection subtorus.
\end{enumerate}
The list may be compiled deterministically from the standard rectangular
seed by monotone Horn closure under the two orientations of all $R$ short
Pl\"ucker relations.  This constructs no mutation-graph vertices and uses
output-sensitive time and space $O(k(N+R))$, where
\begin{equation}\label{eq:relation-count}
 24R=N k(k-1)(n-k)(n-k-1).
\end{equation}
The bound is polynomial in the explicit output scale $N$ and in $n$, not in
the bit length of the pair $(k,n)$.
At $w=0$, the theorem gives the undeformed Laurent presentation
\begin{equation}\label{eq:undeformed}
 I_{k,n}S=\langle\cE_{k,n}\rangle.
\end{equation}
Thus $\cE_{k,n}$ recognizes and controls the entire \emph{positive tropical}
support, including boundaries, but is not asserted to be an ordinary tropical
basis or a universal basis over arbitrary weights or monomial orders.
\end{theorem}

\begin{corollary}[Projective very-affine degeneration]\label{cor:projective}
Quotienting the common Pl\"ucker scaling gives a smooth geometrically
integral complete-intersection degeneration of the projective very-affine
Grassmannian of dimension
\[
 D-1=k(n-k).
\]
\end{corollary}

For a weight $w$ and a short Pl\"ucker relation $F$, let $M_w(F)$ be the
set of monomials of $F$ of least $w$-weight.  The \emph{short-relation fan}
$\Sigma^+_{k,n}$ is the fan structure on $\Trop^+\Gr(k,n)$ whose relatively
open cones are the nonempty sets of weights with prescribed sets $M_w(F)$
for all short relations $F$; it is the restriction to $\Trop^+\Gr(k,n)$ of
the common refinement of the inner normal fans of the Newton polytopes of
the short relations.  Its maximal cones are exactly the strict cones of
Definition~\ref{def:strict} (Corollary~\ref{cor:strict-torus}).

\begin{corollary}[What the fixed list detects]\label{cor:separation}
For $w,v\in\Trop^+\Gr(k,n)$ the following are equivalent:
\begin{enumerate}[label=(\alph*)]
\item $M_w(F)=M_v(F)$ for every $F\in\cE_{k,n}$;
\item $\inw_w(I_{k,n}S)=\inw_v(I_{k,n}S)$;
\item $M_w(F)=M_v(F)$ for every short Pl\"ucker relation $F$.
\end{enumerate}
Thus the Laurent initial ideal is constant on each relatively open cone of
$\Sigma^+_{k,n}$ and takes different values on different cones.
\end{corollary}

\begin{corollary}[Minimum size]\label{cor:minimum}
A set of short Pl\"ucker relations whose positive tropical hypersurfaces cut
out $\Trop^+\Gr(k,n)$ has at least $N-D$ members, and a generating set of
$I_{k,n}S$ has at least $N-D$ elements.  The list $\cE_{k,n}$ has exactly
$N-D$ members and is of both kinds.
\end{corollary}

\paragraph{Hypotheses and scope.}
The theorem concerns only weights in $\Trop^+\Gr(k,n)$. Positivity refers to the tropical support, not to the signs of the entries of $w$.  It is a statement in the Laurent ring $S$, in which every
Pl\"ucker coordinate is inverted: it says nothing about the unsaturated
affine initial ideal in the polynomial Pl\"ucker ring or about components in
the coordinate boundary, and the list is not asserted to be a reduced
lexicographic or graded reverse lexicographic Gr\"obner basis there.
Part~(f) needs every fixed initial to be binomial: at a boundary weight
where some fixed initial keeps all three terms, the degeneration is a smooth
complete intersection by part~(e), but it is not a torus
(Corollary~\ref{cor:strict-torus}).
Irredundancy in part~(a) means that no member of the list can be removed,
and Corollary~\ref{cor:minimum} shows that no family of fewer short
relations will do; minimum cardinality among all positive-tropical
generating sets, which may contain longer polynomials, is not claimed.
Corollary~\ref{cor:separation} concerns Laurent initial ideals only: the
unsaturated affine initial ideals can differ within one cone of
$\Sigma^+_{k,n}$ (Section~\ref{sec:algorithm}).  Sch\"onness over the entire tropical Grassmannian is not asserted
(Section~\ref{sec:related}).  The compiler is not asserted to be optimal or to
produce a shortest mutation walk.

The construction is concrete.  Starting from the rectangular seed, release
a crossing variable whenever the other crossing variable and the four side
variables of a short Pl\"ucker relation are known, and keep the first
release of each nonseed variable.  Mutation connectedness shows that this
closure reaches all $N$ variables, though no mutation path is ever built.
On the positive tropical support each retained initial keeps the crossing
monomial and one or both outer monomials, so elimination is
subtraction-free; specializing the seed to all ones shows that nothing
localized vanishes.  The fixed-initial quotient is then a smooth domain of
the expected dimension, and a dimension squeeze gives
\eqref{eq:main-equality}.  Part (a) comes from lifting the tropical
recurrence, without cancellation, to positive points over a valued field.

On strict maximal positive cones every fixed initial is binomial.  The
first-introduction columns give a unit triangular minor, hence a primitive
lattice and an explicit character map, for every $k$.  Up to an integral
unimodular change of coordinates, this character map agrees with the
Early--Lam ladder chart on every common full-dimensional linearity cell.

\paragraph{Further prior work.}
The positive Dressian equality is due to
\citet[Theorem~3.9]{SpeyerWilliamsPositiveDressian2020} and
\citet[Theorem~9.2]{ArkaniHamedLamSpradlin2021}; the Grassmannian cluster
structure to \citet{Scott2006}; purity and mutation connectedness of weakly
separated collections to \citet{OhPostnikovSpeyer2015}.  Seed-associated toric degenerations go back to
\citet{RietschWilliams2019} and \citet{BossingerFangFourierHeringLanini2018},
and every initial binomial ideal of $I_{2,n}$ is prime
\citep[Corollary~4.4]{SpeyerSturmfels2004}.  Small very-affine Grassmannians
are known to be sch\"on.  In particular, writing $\Gr_0(k,n)$ for the open
cell on which no Pl\"ucker coordinate vanishes, every initial degeneration of
$\Gr_0(3,7)$ is smooth and irreducible \citep[Theorem~1.2]{Corey2021}, so
the smoothness and integrality in part (e) are known at $(k,n)=(3,7)$ for every tropical weight, and $\Gr_0(3,8)$ is
sch\"on \citep{CoreyLuber2023}.

\paragraph{Signed extension.}
Section~\ref{sec:signed} runs the same closure on the big pairs of
a uniform realizable chirotope.  Whenever some $D$-element seed closes, this
gives equality of the chirotropical Dressian and Grassmannian, and
the relations that first release each coordinate then generate the Laurent
initial ideal at every weight of that support
(Theorem~\ref{thm:signed-laurent}).  A finite
census, reported with its evidence status in
Appendix~\ref{sec:signed-extension}, applies this criterion to all
$4{,}381$ rank-three classes on nine elements; where it finds no such seed,
the equality is left open.  For six and seven elements,
Proposition~\ref{prop:orthant-canonical}, proved there only in outline,
identifies the resulting orthant-chart forms with canonical forms.  Nothing
else in the paper depends on Section~\ref{sec:signed} or on that appendix.

\section{Positive tropical support and lineality}\label{sec:positive}

Let $S_0\in\binom{[n]}{k-2}$ and let $a<b<c<d$ be cyclically ordered outside
$S_0$.  The signed three-term relation is
\begin{equation}\label{eq:three-term}
 F_{S_0;a,b,c,d}
 =p_{S_0ab}p_{S_0cd}-p_{S_0ac}p_{S_0bd}
  +p_{S_0ad}p_{S_0bc}=0.
\end{equation}
Its crossing monomial is the negative middle term.  The positive tropical
condition is
\begin{equation}\label{eq:positive-condition}
 w_{S_0ac}+w_{S_0bd}
 =\min\{w_{S_0ab}+w_{S_0cd},
         w_{S_0ad}+w_{S_0bc}\}.
\end{equation}
Consequently the initial form of \eqref{eq:three-term} is, up to sign,
exactly one of
\begin{equation}\label{eq:initial-trichotomy}
\begin{split}
 &p_{S_0ac}p_{S_0bd}-p_{S_0ab}p_{S_0cd},\\
 &p_{S_0ac}p_{S_0bd}-p_{S_0ad}p_{S_0bc},\\
 &p_{S_0ac}p_{S_0bd}-p_{S_0ab}p_{S_0cd}
                         -p_{S_0ad}p_{S_0bc}.
\end{split}
\end{equation}
The third case is the positive boundary case in which all three monomials
tie.  In particular, a positive initial is never a monomial and never an
outer-only binomial.

Following \citet[Definition~2.3]{BrandenburgLohoSinn2024}, a finite subset
$G\subset I_{k,n}$ is a set of \emph{positive-tropical generators} if the
intersection of its positive tropical hypersurfaces equals the positive
tropicalization of the variety.  This signed notion is weaker than being an
ordinary tropical basis.  The complete family of three-term Pl\"ucker
relations is a set of positive-tropical generators by the positive Dressian
equality below \citep[Example~2.6]{BrandenburgLohoSinn2024};
Theorem~\ref{thm:main}(a) extracts the fixed subfamily $\cE_{k,n}$.

\begin{definition}\label{def:strict}
A positive weight is \emph{strict} if exactly one outer expression attains
the minimum in every relation \eqref{eq:positive-condition}.  A strict
positive signature records those binary choices.  Its cone is
\emph{full-dimensional} if it has dimension $(k-1)(n-k-1)$ modulo Pl\"ucker
lineality, equivalently ambient dimension $D$ after lineality is restored.
\end{definition}

The equality
\begin{equation}\label{eq:positive-dressian}
 \Trop^+\Gr(k,n)=\Dr^+(k,n)
\end{equation}
is \citet[Theorem~3.9]{SpeyerWilliamsPositiveDressian2020}; see also
\citet[Theorem~9.2]{ArkaniHamedLamSpradlin2021}.  It identifies the support
defined by \eqref{eq:positive-condition} with the positive tropical
Grassmannian itself, not only a prevariety.  The proof below uses it for the
trichotomy \eqref{eq:initial-trichotomy} and for properness of the Laurent
initial ideal.

The real Pl\"ucker lineality space is
\begin{equation}\label{eq:lineality}
 \cL_{k,n}=\left\{
  \left(\sum_{i\in I}\alpha_i\right)_{I\in\cP_{k,n}}:
  \alpha\in\RR^n
 \right\}.
\end{equation}
It has dimension $n$.  The positive fan modulo lineality has dimension
$(k-1)(n-k-1)$, and
\begin{equation}\label{eq:dimension-accounting}
 (k-1)(n-k-1)+n=k(n-k)+1=D.
\end{equation}
Adding an element of $\cL_{k,n}$ does not change the initial ideal.  The
Pl\"ucker ideal is homogeneous for the corresponding $\ZZ^n$-grading; every
multihomogeneous component is shifted uniformly, and the initial ideal is
generated by initial forms of multihomogeneous elements.

Let $e_i^{\mathrm{inc}}\in\ZZ^{\cP_{k,n}}$ be the incidence vector of
$k$-subsets containing $i$, and let ${\bf1}$ be the global all-one vector.

\begin{lemma}[Saturated integral lineality]\label{lem:lineality}
The integral points in the real lineality space have basis
\[
 e_1^{\mathrm{inc}},\ldots,e_{n-1}^{\mathrm{inc}},{\bf1}.
\]
In particular, the integral lineality lattice is saturated.
\end{lemma}

\begin{proof}
The omitted incidence vector satisfies
\[
 e_n^{\mathrm{inc}}=k{\bf1}-\sum_{i=1}^{n-1}e_i^{\mathrm{inc}}.
\]
Conversely, suppose an integral vector in the real lineality space has
$v_I=\sum_{i\in I}\alpha_i$.  For distinct $r,s$, choose a
$(k-1)$-subset disjoint from them and compare the two coordinates obtained by
adjoining $r$ and $s$.  This gives $\alpha_r-\alpha_s\in\ZZ$.  Write
$\alpha_i=\alpha_n+z_i$ with $z_i\in\ZZ$ and $z_n=0$.  Integrality of one
$k$-subset coordinate gives $k\alpha_n\in\ZZ$, and hence
\[
 v=\sum_{i<n}z_i e_i^{\mathrm{inc}}+(k\alpha_n){\bf1}.
\]
The displayed generators are independent, proving the claim.
\end{proof}

\section{Direct compilation of the fixed list}\label{sec:walk}

Two $k$-subsets are weakly separated in the usual cyclic sense.  Every
maximal weakly separated collection in $\binom{[n]}k$ has $D$ elements.  If
a collection contains
\[
 p_{S_0ab},\ p_{S_0bc},\ p_{S_0cd},\ p_{S_0ad},\ p_{S_0ac},
\]
a square move replaces the old crossing variable $p_{S_0ac}$ by the new
crossing variable $p_{S_0bd}$, with exchange equation
\[
 p_{S_0ac}p_{S_0bd}
 =p_{S_0ab}p_{S_0cd}+p_{S_0ad}p_{S_0bc}.
\]
Purity and mutation connectedness are due to
\citet{OhPostnikovSpeyer2015}; the exchanges are compatible with the
Grassmannian cluster structure of \citet{Scott2006}.

Write $[a]=\{1,\ldots,a\}$, with $[0]=\varnothing$.  We use the standard
rectangular seed
\begin{equation}\label{eq:rectangular-seed}
 \cW_0=\{[k]\}\cup
 \left\{
 [a]\cup\{b,b+1,\ldots,b+k-a-1\}:
 \begin{array}{l}
 0\le a\le k-1,\\[-0.2em]
 a+2\le b\le n-k+a+1
 \end{array}
 \right\}.
\end{equation}
It has $D$ elements and is a maximal weakly separated collection.

For each short relation, form two oriented rules.  The rule targeting
$p_{S_0ac}$ has prerequisites $p_{S_0bd}$ and the four side variables; the
other rule reverses the two crossing variables.  Let $C$ be the least set of
Pl\"ucker variables containing $\cW_0$ and closed under all these rules.

\begin{proposition}[Direct closure compiler]\label{prop:compiler}
The closure $C$ is all of $\cP_{k,n}$.  Retaining the first rule that releases
each nonseed variable gives exactly $N-D$ chronological short Pl\"ucker
relations.  A prerequisite-counter implementation with a deterministic FIFO
queue uses no mutation-graph vertices and has output-sensitive time and space
$O(k(N+R))$.
\end{proposition}

\begin{proof}
Fix $I\in\cP_{k,n}$.  The singleton $\{I\}$ extends, by finiteness, to a
maximal weakly separated collection $\cW_I$.  Mutation connectedness gives a
square-move path from $\cW_0$ to $\cW_I$.  Induct along this path.  If every
variable of a source collection lies in $C$, then the old crossing variable
and all four side variables of its next mutation lie in $C$.  The
corresponding oriented rule therefore adds the new crossing variable, so the
target collection also lies in $C$.  It follows that $I\in C$.  Since $I$ was
arbitrary, $C=\cP_{k,n}$.

Closure is monotone, so processing enabled rules in any fixed order cannot
block a later release.  Beginning with $D$ seed variables, the first releases
introduce each of the other $N-D$ variables exactly once.

There are $R$ short relations, two oriented rules per relation, and five
prerequisite slots per rule.  Store each missing incidence once, decrement it
once when its variable is released, and enqueue each rule once when its count
reaches zero.  Thus, after interning the Pl\"ucker keys, the event work and
storage are $O(N+R)$.  Charging $O(k)$ for constructing and hashing a
length-$k$ key gives $O(k(N+R))$.  Direct factorial cancellation gives
\eqref{eq:relation-count}.
\end{proof}

Order the first-released target variables as $x_1,\ldots,x_{N-D}$.  The
retained signed equation at step $j$ has the form
\begin{equation}\label{eq:chronological-exchange}
 F_j=x_j u_j-A_j-B_j,
\end{equation}
where $u_j$ is the old crossing variable and $A_j,B_j$ are the two outer
quadratic monomials.

\begin{lemma}[Chronology]\label{lem:chronology}
Every variable occurring in $u_j,A_j,B_j$ belongs to $\cW_0$ or to
$\{x_1,\ldots,x_{j-1}\}$.
\end{lemma}

\begin{proof}
The releasing rule requires the old crossing variable and all four side
variables to have been released already.  No later target can therefore occur
in \eqref{eq:chronological-exchange}.
\end{proof}

The fixed list
\[
 \cE_{k,n}=\{F_1,\ldots,F_{N-D}\}
\]
is independent of $w$.  No weight-specific signature table, cluster
traversal, or Gr\"obner computation is used to construct it.  It depends on
the displayed seed and the fixed relation/FIFO ordering conventions; these
are not asserted to be canonical or optimal.

\begin{lemma}[Universal unit minor]\label{lem:unit-minor}
Choose either binomial in the first two lines of
\eqref{eq:initial-trichotomy} for each $F_j$.  The resulting exponent rows,
restricted to the first-introduction columns $x_1,\ldots,x_{N-D}$, form a
triangular matrix with diagonal entries $\pm1$.
\end{lemma}

\begin{proof}
Both binomial choices contain $x_ju_j$.  Lemma~\ref{lem:chronology} says that
every other variable in the selected binomial appeared earlier.  The
coefficient of the new-variable exponent is therefore $\pm1$, while every
later first-introduction column has coefficient zero.  Ordering rows and
columns chronologically gives the claimed unit triangular minor.
\end{proof}

\section{Boundary elimination and proof of the main theorem}\label{sec:proof}

The main point is that a three-way boundary tie does not obstruct the
chronological elimination.  It replaces one monomial numerator by a sum of
two monomials.

\begin{lemma}[One Laurent elimination]\label{lem:one-elimination}
Let $A$ be a domain, let $u\in A^\times$, and let $0\ne f\in A$.  Then
\[
 A[x^{\pm1}]/\langle ux-f\rangle\cong A[f^{-1}].
\]
\end{lemma}

\begin{proof}
Send $x$ to $f/u$.  Its inverse maps to $u/f$, so this defines a map to
$A[f^{-1}]$.  Conversely, $f=ux$ is a unit in the quotient, hence the map
$A\to A[x^{\pm1}]/\langle ux-f\rangle$ extends across $A[f^{-1}]$.
The two maps are inverse.
\end{proof}

Fix $w\in\Trop^+\Gr(k,n)$ and put
\begin{equation}\label{eq:Jw}
 J_w=\big\langle\inw_w(F_j):1\le j\le N-D\big\rangle\subset S.
\end{equation}
By \eqref{eq:initial-trichotomy}, write
\[
 \inw_w(F_j)=x_ju_j-f_j,
\]
where before earlier substitutions $f_j$ is $A_j$, $B_j$, or $A_j+B_j$.

\begin{proposition}[Iterated localization]\label{prop:localization}
There are nonzero Laurent polynomials $g_1,\ldots,g_{N-D}$ in the seed
variables such that
\begin{equation}\label{eq:iterated-localization}
 S/J_w\cong
 \QQ[p_I^{\pm1}:I\in\cW_0]
 [g_1^{-1},\ldots,g_{N-D}^{-1}].
\end{equation}
Consequently $J_w$ is prime, has height $N-D$, and is generated by a regular
sequence.  Its quotient is smooth and geometrically integral of dimension
$D$.
\end{proposition}

\begin{proof}
Put $r=N-D$, set $R_0=\QQ[p_I^{\pm1}:I\in\cW_0]$, and write
\[
 J_j=\langle\inw_w(F_1),\ldots,\inw_w(F_j)\rangle,
 \qquad J_0=0.
\]
Induction on $j$ shows that there are nonzero $g_1,\ldots,g_j\in R_0$ such
that, with $R_j=R_0[g_1^{-1},\ldots,g_j^{-1}]$,
\begin{equation}\label{eq:stage-j-quotient}
 S/J_j\cong
 R_j[x_{j+1}^{\pm1},\ldots,x_r^{\pm1}].
\end{equation}
For $j=0$, this is the decomposition of $S$ into its seed and nonseed
Laurent variables.  Assume the assertion through $j-1$.  Under that
identification, Lemma~\ref{lem:chronology} puts $u_j$ and the substituted
numerator $f_j$ in $R_{j-1}$, with $u_j$ a unit and with neither expression
involving $x_j,\ldots,x_r$.

It remains to prove $f_j\ne0$.  Specialize every seed variable to $1$ and
perform the same recurrences.  Initially every value is the positive rational
number $1$.  At every later step, $u_j,A_j,B_j$ have positive rational
values.  The chosen numerator is one of the two positive monomials or their
sum, so it evaluates positively, and $x_j=f_j/u_j$ does as well.  Thus the
specialization remains defined and no $f_j$ is the zero rational function.

Because $R_{j-1}=R_0[g_1^{-1},\ldots,g_{j-1}^{-1}]$, clear a denominator
that is already a unit there: choose $h_j\in R_{j-1}^{\times}$ so that
$g_j=h_jf_j$ lies in $R_0$.  Then $g_j\ne0$ and
\[
 R_{j-1}[f_j^{-1}]=R_{j-1}[g_j^{-1}]=R_j.
\]
Lemma~\ref{lem:one-elimination}, with the future Laurent variables carried
along freely, proves \eqref{eq:stage-j-quotient}.  At stage $j-1$ the
ambient quotient is a domain and $u_jx_j-f_j$ is a nonzero element involving
the still-free variable $x_j$; it is therefore a nonzero divisor.  Induction
proves \eqref{eq:iterated-localization} and shows directly that the original
ordered equations form a regular sequence of length $N-D$.  Finally, a
localization of a Laurent polynomial ring remains a geometrically integral
smooth domain.  It is of finite type over $\QQ$ and its fraction field
$\QQ(p_I:I\in\cW_0)$ has transcendence degree $|\cW_0|=D$, so its Krull
dimension is $D$ \cite[Lemma~10.116.1, Tag~00P0]{Stacks}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The trichotomy in part (c) is \eqref{eq:initial-trichotomy} together with
Lemma~\ref{lem:chronology}.  Proposition~\ref{prop:localization} proves part
(d) and the asserted geometric properties of the fixed-initial quotient.

Set $K_w=\inw_w(I_{k,n}S)$.  Every generator of $J_w$ is an initial form of
an element of $I_{k,n}S$, so
\begin{equation}\label{eq:containment}
 J_w\subseteq K_w.
\end{equation}
The ideal $K_w$ is proper: by \eqref{eq:positive-dressian}, $w$ lies in the
actual tropicalization of the very-affine Grassmannian, equivalently its
Laurent initial ideal is not the unit ideal.

Moreover,
\begin{equation}\label{eq:dimension-preservation}
 \dim S/K_w=\dim S/I_{k,n}S=D.
\end{equation}
To see this, note first that $K_w=\inw_w(I_{k,n})S$, because Laurent
monomials are units.  The weights with the same initial ideal of the
homogeneous ideal $I_{k,n}$ as $w$ form the relative interior of a rational
polyhedral cone \citep[Theorem~2.5.3 and Corollary~2.5.12]{MaclaganSturmfels2015},
so after replacing $w$ by a rational point of that cone and scaling we may
assume $w\in\ZZ^N$.  Let
\[
 \varphi:S[t]\longrightarrow(S/I_{k,n}S)[t^{\pm1}],\qquad
 p_I\longmapsto t^{-w_I}p_I,\quad t\longmapsto t,
\]
and put $A=S[t]/\ker\varphi$.  As a subring of a domain, $A$ is a
finitely generated $\QQ$-domain.  Inverting $t$ gives
$A[t^{-1}]\cong(S/I_{k,n}S)[t^{\pm1}]$, which has the same fraction field
and dimension $D+1$; hence $\dim A=D+1$.  Next,
$A/tA\cong S/K_w$.  Indeed, for $f\in I_{k,n}S$ with minimal $w$-weight
$W$, the element $t^{-W}f(t^{w}p)$ lies in $S[t]$ and in $\ker\varphi$, and
reduces to $\inw_w(f)$ at $t=0$.  Conversely, if $g=\sum_jt^jg_j\in\ker\varphi$,
the coefficient of each power of $t$ in $\varphi(g)$ is an element $h$ of
$I_{k,n}S$, and the part of $h$ coming from $g_0$ is either zero or the
initial form $\inw_w(h)$, since every other term of $h$ has larger
$w$-weight; so $g_0\in K_w$.
Since $K_w$ is proper, $t$ is a nonzero nonunit of $A$.  By Krull's
principal ideal theorem every minimal prime $P$ over $tA$ has height one, and
in a finitely generated domain over a field $\dim A/P=\dim A-\operatorname{ht}P=D$.
So every irreducible component of $\Spec(S/K_w)$ has dimension $D$, which is
\eqref{eq:dimension-preservation}.

By Proposition~\ref{prop:localization}, $S/J_w$ is a finite-type
$D$-dimensional domain.  If \eqref{eq:containment} were strict, the image of
$K_w$ would be a nonzero proper ideal in that domain.  Every prime over it
would have positive height, forcing $\dim S/K_w\le D-1$, contrary to
\eqref{eq:dimension-preservation}.  Hence $J_w=K_w$, proving
\eqref{eq:main-equality}, hence part (c); together with
Proposition~\ref{prop:localization}, this also proves part (e).

If every fixed initial is binomial, Lemma~\ref{lem:unit-minor} makes their
exponent-row lattice primitive of rank $N-D$.  Dividing the generators by
Laurent monomials gives the trivial-character lattice ideal.  A basis of the
primitive lattice extends to a basis of $\ZZ^N$, and the induced monomial
torus automorphism sends the ideal to
\[
 \langle z_1-1,\ldots,z_{N-D}-1\rangle.
\]
This proves part (f).  Finally, $w=0$ makes every initial equal the original
trinomial $F_j$, so \eqref{eq:main-equality} specializes to
\eqref{eq:undeformed}.
\end{proof}

It remains to prove the recognition and chart assertions in parts (a) and
(b).  Put
\[
 \cP(\cE_{k,n})=
 \left\{w\in\RR^N:
 w(x_j)+w(u_j)=\min\{w(A_j),w(B_j)\}\text{ for every }j\right\}.
\]

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)--(b)]
First let $w$ be the valuation of a positive point of the very-affine
Grassmannian.  In every exchange identity
\[
 x_ju_j=A_j+B_j
\]
the two summands on the right have positive leading coefficients.  They
cannot cancel, so
\[
 \operatorname{val}(x_j)+\operatorname{val}(u_j)
 =\min\{\operatorname{val}(A_j),\operatorname{val}(B_j)\}.
\]
The equations define a closed polyhedral set, and taking valuation closures
gives
\[
 \Trop^+\Gr(k,n)\subseteq\cP(\cE_{k,n}).
\]

For the converse, use the ordered Hahn field
$\mathbb K=\RR((t^{\RR}))$, with valuation in $\RR$ and positivity defined
by the leading coefficient.  Take $w\in\cP(\cE_{k,n})$.  For every seed
variable $p_I\in\cW_0$, set $p_I(t)=t^{w_I}$.  Proceed chronologically and
define
\begin{equation}\label{eq:positive-hahn-recurrence}
 x_j(t)=\frac{A_j(t)+B_j(t)}{u_j(t)}.
\end{equation}
All previously constructed coordinates are positive nonzero Hahn elements;
hence so are the numerator, denominator, and new coordinate in
\eqref{eq:positive-hahn-recurrence}.  Even when the two outer valuations tie,
their positive leading coefficients add rather than cancel.  Inductively,
\[
 \operatorname{val}(x_j(t))
 =\min\{w(A_j),w(B_j)\}-w(u_j)=w(x_j).
\]
The constructed point satisfies every equation in $\cE_{k,n}$.  By the
already proved undeformed presentation \eqref{eq:undeformed}, it therefore
lies in the very-affine Grassmannian and has valuation exactly $w$.

This Hahn-field construction is compatible with the usual Puiseux-closure
definition.  For rational seed weights the same recurrence uses positive
real Puiseux series.  Rational seed vectors are dense in $\RR^D$, while the
tropical recurrence
\[
 \Phi_{k,n}:\RR^{\cW_0}\longrightarrow\RR^{\cP_{k,n}},
 \qquad
 w(x_j)=\min\{w(A_j),w(B_j)\}-w(u_j),
\]
is continuous.  Closing the rational image gives the full real image, so
$\cP(\cE_{k,n})\subseteq\Trop^+\Gr(k,n)$ in the standard convention.  This
proves \eqref{eq:fixed-positive-generators}.

The map $\Phi_{k,n}$ leaves the seed coordinates unchanged and each later
coordinate is the minimum of two integral linear forms minus an integral
linear form.  It is therefore piecewise integral-linear.  Literal projection
to $\cW_0$ is a left inverse, while the fixed equations force every nonseed
coordinate recursively, so it is also a right inverse on the image.  This
proves the PL-homeomorphism assertion.

Every square-move equation is homogeneous for the $\ZZ^n$ Pl\"ucker
multigrading.  If
\[
 \ell_I(\alpha)=\sum_{i\in I}\alpha_i,
\]
then induction in the recurrence gives
\[
 \Phi_{k,n}(s+\ell(\alpha)|_{\cW_0})
 =\Phi_{k,n}(s)+\ell(\alpha).
\]
Thus the chart is equivariant for the full rank-$n$ lineality space
\eqref{eq:lineality}; after quotienting, its dimension is
$D-n=(k-1)(n-k-1)$.

Finally, fix $j$ and follow the recurrence from any seed vector through
order $j-1$.  Instead of the prescribed value
\[
 r_j=\min\{w(A_j),w(B_j)\}-w(u_j),
\]
assign $w(x_j)=r_j+1$, and then resume the recurrence for every later
variable.  All fixed positive equations except the $j$th hold.  The $j$th
fails, and later equations cannot alter the already assigned coordinate.
Because $F_j$ is itself a signed Pl\"ucker relation, this weight is not in
$\Trop^+\Gr(k,n)$.  Deleting any fixed equation therefore strictly enlarges
the positive prevariety.  The list is irredundant, as claimed.
\end{proof}

\begin{remark}[Prior chart theorems]\label{rem:chart-prior}
The global piecewise-linear chart in part (b) is not new; the prior chart
theorems are recalled in Section~\ref{sec:introduction}.  In particular,
\citet[Theorem~7.3]{ArkaniHamedLamSpradlin2021} prove that projection to a
positroid cluster identifies the positive Dressian with the corresponding
real coordinate space, with integral piecewise-linear transition maps, and
their proof also proceeds by iterated three-term substitutions.  The point here is the
fixed realization by exactly $N-D$ original Pl\"ucker equations and its
simultaneous Laurent weight-Gr\"obner property.  The deletion argument
proves irredundancy of this list; Corollary~\ref{cor:minimum} gives minimum
size among families of short relations, not among all positive-tropical
generating sets.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:projective}]
The equations are homogeneous for common Pl\"ucker scaling.  Choose a seed
index $I_0\in\cW_0$.  The diagonal action
$\lambda\cdot p_I=\lambda p_I$ of $\mathbb G_m$ on the Pl\"ucker torus is
free, and every orbit meets the section $p_{I_0}=1$ exactly once.  Thus this
section represents the geometric quotient; on coordinate rings it is
equivalently the degree-zero subring of $S/J_w$, generated by the ratios
$p_I/p_{I_0}$.

Applying $p_{I_0}=1$ to \eqref{eq:stage-j-quotient} replaces the
$D$-variable seed Laurent ring by a Laurent polynomial ring in $D-1$
variables.  The same nonzero $g_j$ become their dehomogenizations; their
nonvanishing also follows from the all-one specialization used above.
Hence the quotient section is an iterated localization of a
$(D-1)$-variable Laurent polynomial ring.  It is smooth and geometrically
integral of dimension $D-1$.  The same stage-by-stage display leaves the
$N-D$ dehomogenized equations a regular sequence in the
$(N-1)$-dimensional ambient quotient torus, so the complete-intersection
codimension is unchanged.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:separation}]
The initial form $\inw_w(F)$ is the sum of the terms of $F$ whose monomials
lie in $M_w(F)$.  So (a) gives the same fixed initials at $w$ and $v$, and
Theorem~\ref{thm:main}(c) gives (b).  Clearly (c) implies (a).

Assume (b) and write $K$ for the common ideal; it is proper, as shown in the
proof of Theorem~\ref{thm:main}.  Grade $S$ by $w$-weight, so that each
Laurent monomial is homogeneous.  The ideal $K$ is generated by the
homogeneous elements $\inw_w(f)$, $f\in I_{k,n}S$, so every homogeneous
component of an element of $K$ lies in $K$.  Let $F$ be a short relation.
Then $\inw_v(F)\in K$, and by \eqref{eq:initial-trichotomy} it has two or
three terms.  A homogeneous component consisting of one term would be a
unit of $S$ in $K$.  So $\inw_v(F)$ has a single component: all monomials
in $M_v(F)$ have the same $w$-weight.  The sets $M_v(F)$ and $M_w(F)$ each
contain at least two of the three monomials of $F$ (by
\eqref{eq:initial-trichotomy}), so they share one, and
its $w$-weight is the least.  Hence $M_v(F)\subseteq M_w(F)$, and
exchanging $w$ and $v$ gives (c).

The sets of weights with prescribed $M_w(F)$ for all short $F$ are the
relatively open cones of the common refinement in the definition of
$\Sigma^+_{k,n}$; membership in $\Trop^+\Gr(k,n)$ depends only on these
sets, by \eqref{eq:positive-condition} and
\eqref{eq:positive-dressian}.  The final assertion is therefore the
equivalence of (b) and (c).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:minimum}]
Let $w^0_I=\sum(n-j)$, the sum over pairs $i<j$ in $I$; it is the
valuation of the Vandermonde point $p_I=\prod_{i<j\in I}(x_j-x_i)$ with
$x_i=t^{n-i}$.  Take a short relation with indices $S_0;a<b<c<d$.  For
$y,z\notin S_0$ the weight $w^0_{S_0yz}$ is a sum of contributions of the
single indices $y$ and $z$ with respect to $S_0$, plus $n-\max(y,z)$.  The
single-index contributions are the same for all three monomials of the
relation, and the pair contributions are $(n-b)+(n-d)$ for
$p_{S_0ab}p_{S_0cd}$ and $(n-c)+(n-d)$ for both $p_{S_0ac}p_{S_0bd}$ and
$p_{S_0ad}p_{S_0bc}$.  Thus every short relation satisfies
\eqref{eq:positive-condition} at $w^0$, with the crossing monomial and
$p_{S_0ad}p_{S_0bc}$ tied and $p_{S_0ab}p_{S_0cd}$ larger by $c-b>0$.  By
Theorem~\ref{thm:main}(a), $w^0\in\Trop^+\Gr(k,n)$, and it is strict for
every short relation at once.

Hence there is a neighbourhood $U$ of $w^0$ on which each short relation
keeps its strict choice, so that on $U$ its positive tropical hypersurface
is the hyperplane on which the crossing monomial and $p_{S_0ad}p_{S_0bc}$
have equal weight.  For a set $\mathcal G$ of $m$ short relations, the
intersection of their positive tropical hypersurfaces meets $U$ in
$U\cap L$, for a linear subspace $L$ of dimension at least $N-m$.  On $U$
every recurrence \eqref{eq:tropical-recurrence} is linear, so by
Theorem~\ref{thm:main}(b) the set $U\cap\Trop^+\Gr(k,n)$ is $U\cap L'$ for
the $D$-dimensional graph $L'$ of a linear map from the seed coordinates.
If $\mathcal G$ cuts out $\Trop^+\Gr(k,n)$, then $U\cap L=U\cap L'$, so $L=L'$ and
$N-m\le D$.

For the second assertion, $I_{k,n}S$ is prime and $S/I_{k,n}S$ has
dimension $D$ (the case $w=0$ of Proposition~\ref{prop:localization} and
Theorem~\ref{thm:main}(c)), so $I_{k,n}S$ has height $N-D$ in the
$N$-dimensional domain $S$.  By Krull's height theorem an ideal generated
by $m$ elements has minimal primes of height at most $m$, so $m\ge N-D$.
Theorem~\ref{thm:main}(a) and \eqref{eq:undeformed} show that $\cE_{k,n}$
is of both kinds.
\end{proof}

\section{Strict cones, character lattices, and ladder charts}\label{sec:strict}

Theorem~\ref{thm:main} needs neither genericity nor lattice theory.  On a
strict full-dimensional positive cone, however, all three-term initials are
binomial and the complete exponent lattice has a useful explicit
description.

Let $C_\sigma$ be such a cone, let $w\in\relint(C_\sigma)$, and let
$L_\sigma\subset\ZZ^{\cP_{k,n}}$ be the lattice generated by the exponent
differences of \emph{all} selected positive three-term binomials.

\begin{proposition}[The complete selected lattice]\label{prop:lattice}
The $N-D$ rows indexed by $\cE_{k,n}$ form a $\ZZ$-basis of $L_\sigma$.
Thus $L_\sigma$ is primitive of rank $N-D$, and
\[
 \inw_w(I_{k,n}S)=I_{L_\sigma}.
\]
\end{proposition}

\begin{proof}
Lemma~\ref{lem:unit-minor} gives a primitive rank-$(N-D)$ sublattice
$L'_\sigma\subseteq L_\sigma$.  Every selected exponent row annihilates the
$D$-dimensional ambient span of $C_\sigma$, using
\eqref{eq:dimension-accounting}.  Hence $\rank L_\sigma\le N-D$.
The two lattices have the same rational span, and a primitive sublattice is
the full integral lattice in that span.  Therefore
$L'_\sigma=L_\sigma$.  The ideal equality is Theorem~\ref{thm:main}.
\end{proof}

Give the $D$ variables in $\cW_0$ the standard basis of $\ZZ^D$.  At a
retained strict exchange, let $p_Ap_B$ be the selected outer monomial, let
$p_O$ be the old crossing variable, and let $p_N$ be the new one.  Define
\begin{equation}\label{eq:character-recurrence}
 a_N=a_A+a_B-a_O.
\end{equation}
Collect the character rows $a_I$ into $A_\sigma\in\ZZ^{N\times D}$.

\begin{proposition}[Table-free character map]\label{prop:character}
The seed minor of $A_\sigma$ is the identity and
\[
 L_\sigma=\ker_{\ZZ}(A_\sigma^{\mathsf T}).
\]
Thus $A_\sigma^{\mathsf T}:\ZZ^N\to\ZZ^D$ is surjective, and Laurent normal
forms reduce to integer character arithmetic after the strict choices are
known.
\end{proposition}

\begin{proof}
The identity seed minor gives surjectivity.  Each recurrence
\eqref{eq:character-recurrence} says that its selected introduction row
annihilates $A_\sigma$.  Hence
$L_\sigma\subseteq\ker_{\ZZ}(A_\sigma^{\mathsf T})$.  Both are primitive of
rank $N-D$ by Proposition~\ref{prop:lattice} and surjectivity, so equality
follows.
\end{proof}

We next compare these characters with the positive ladder coordinates of
\citet{EarlyLamNoncrossing2026}.  Put
\[
 q=(k-1)(n-k-1),
\]
and let $T_{k,n,\ZZ}$ be their rank-$q$ integral noncrossing-coordinate
lattice.  Their tropical ladder map
\[
 \rho:T_{k,n}\longrightarrow\Trop^{>0}X(k,n)
\]
is piecewise integral linear because each Pl\"ucker coordinate is a minimum
of integer path-weight forms.  Their planar-basis duality gives integral
functionals $u_J^t$ satisfying $u_J^t(h_K)=\delta_{JK}$ and, modulo
lineality, the reconstruction
\begin{equation}\label{eq:Psi-integral}
 \Psi(\pi)=\sum_Ju_J^t(\pi)t_J.
\end{equation}
Thus $\Psi$ is an integral lattice homomorphism; this does not follow merely
from a set-theoretic bijection on integer points.

Fix a full-dimensional common cell $C$ on which $\rho$ is linear and whose
image has strict signature $\sigma$.  Let $\rho_C$ be its integer slope map
modulo saturated lineality.  Lift those slopes and adjoin the lineality basis
from Lemma~\ref{lem:lineality}.  In row notation this gives
\begin{equation}\label{eq:ladder-matrix}
 B_C[I]=\bigl(\rho_C[I],\mathbf1_{1\in I},\ldots,
 \mathbf1_{n-1\in I},1\bigr)\in\ZZ^{q+n}=\ZZ^D.
\end{equation}

\begin{theorem}[Integral ladder/character equivalence]\label{thm:ladder}
The matrix $B_C$ is primitive of rank $D$, and
\[
 L_\sigma=\ker_{\ZZ}(B_C^{\mathsf T}).
\]
Consequently there is a unique $U_C\in\operatorname{GL}(D,\ZZ)$ such that
\[
 B_C=A_\sigma U_C.
\]
\end{theorem}

\begin{proof}
Early--Lam prove $\Psi\rho=\operatorname{id}$ on positive configuration
space.  Equation~\eqref{eq:Psi-integral} makes $\Psi$ an integral left
inverse of the slope map on $C$, so
$\rho_C(T_{k,n,\ZZ})$ is a split primitive rank-$q$ sublattice modulo
lineality.  Lemma~\ref{lem:lineality} supplies a saturated rank-$n$
lineality lattice.  Together they give a primitive rank-$(q+n)=D$ column
lattice for $B_C$.

Every selected binomial annihilates $B_C$: its ladder coordinates vanish
because its monomials tie on $C$, and its lineality coordinates vanish by
Pl\"ucker multihomogeneity.  Therefore
$L_\sigma\subseteq\ker_{\ZZ}(B_C^{\mathsf T})$.  Both lattices are primitive
of rank $N-D$, so equality follows.  The column lattices of $A_\sigma$ and
$B_C$ are then the same primitive integral annihilator of $L_\sigma$; their
ordered bases differ by a unique unimodular matrix.
\end{proof}

Strictness can be read off the fixed list and off the geometry of the
degeneration.

\begin{corollary}[Strictness, tori and maximal cones]\label{cor:strict-torus}
For $w\in\Trop^+\Gr(k,n)$ the following are equivalent:
\begin{enumerate}[label=(\alph*)]
\item every fixed initial $\inw_w(F_j)$ is a binomial;
\item $w$ is strict;
\item $\Spec(S/\inw_w(I_{k,n}S))$ is a subtorus of the Pl\"ucker torus,
  that is, a closed subgroup isomorphic to a torus;
\item over an algebraic closure $\overline{\QQ}$,
  $\Spec(S/\inw_w(I_{k,n}S))$ is isomorphic as a variety to a torus.
\end{enumerate}
Moreover, the strict weights form a dense open subset of
$\Trop^+\Gr(k,n)$, every strict cone is full-dimensional, and the maximal
cones of $\Sigma^+_{k,n}$ are exactly the strict cones.
\end{corollary}

\begin{proof}
Write $K_w=\inw_w(I_{k,n}S)$ and $V=\Spec(S/K_w)$.  By
\eqref{eq:initial-trichotomy}, $w$ is strict exactly when every short
relation has a binomial initial form, so (b) implies (a).  If (a) holds, the
proof of Theorem~\ref{thm:main}(f) gives a monomial automorphism of the
ambient torus taking $K_w$ to $\langle z_1-1,\ldots,z_{N-D}-1\rangle$; so $V$
is the subgroup $\{z_1=\cdots=z_{N-D}=1\}\cong\mathbb G_m^D$, which gives
(c) and (d).

Suppose (b) fails.  Then some short relation $F=F_{S_0;a,b,c,d}$ has all
three monomials of least weight, and $F$ itself lies in $K_w$.  Write it as
$XU-A-B$ up to sign, with $X=p_{S_0ac}$, $U=p_{S_0bd}$,
$A=p_{S_0ab}p_{S_0cd}$ and $B=p_{S_0ad}p_{S_0bc}$.  At the identity of the
torus $F$ takes the value $\pm1$, so $V$ does not contain the identity and
(c) fails.  For (d), note that $p_{S_0ab},p_{S_0bc},p_{S_0cd},p_{S_0ad}$ and
$p_{S_0ac}$ are pairwise weakly separated, and extend them to a maximal
weakly separated collection $\cW$.  The proof of
Proposition~\ref{prop:compiler} uses of $\cW_0$ only that it is a maximal
weakly separated collection, and Lemma~\ref{lem:chronology},
Proposition~\ref{prop:localization} and the squeeze in the proof of
Theorem~\ref{thm:main}(c), whose other ingredients concern $K_w$ alone, use
only chronology and \eqref{eq:initial-trichotomy}.  So they hold with $\cW$ in place of
$\cW_0$: $S/K_w$ is a localization of the Laurent polynomial ring in the
variables of $\cW$, and the same holds after extending scalars to
$\overline{\QQ}$.  In particular the four side variables are algebraically
independent in the coordinate ring $\overline{\QQ}[V]$.  Hence $u=A/B$ is a
unit of $\overline{\QQ}[V]$ outside $\overline{\QQ}$, and so is
$1+u=XU/B$, since $XU=A+B$ on $V$.  In
$\overline{\QQ}[t_1^{\pm1},\ldots,t_D^{\pm1}]$ the units are the $ct^\alpha$
with $c\ne0$, and if $ct^\alpha$ and $1+ct^\alpha$ are both units then
$\alpha=0$.  An isomorphism of varieties induces an isomorphism of
coordinate rings over $\overline{\QQ}$, so (d) fails.

For the remaining assertions, fix a short relation $F$ and a collection
$\cW$ as above.  By the proof of Theorem~\ref{thm:main}(b) with $\cW$ in
place of $\cW_0$ \citep[see also][Theorem~7.3]{ArkaniHamedLamSpradlin2021},
restriction to the coordinates of $\cW$ is a homeomorphism of
$\Trop^+\Gr(k,n)$ onto $\RR^{\cW}$.  The crossing monomial always attains
the minimum, so $F$ fails to be strict at $w$ exactly when $w(A)=w(B)$, a
proper linear hyperplane in these coordinates.  The weights at which $F$ is
not strict therefore form a closed nowhere dense subset of
$\Trop^+\Gr(k,n)$, and the strict weights, the complement of finitely many
such sets, form a dense open subset.  At a strict weight $w$ every fixed
relation has $w(A_j)\ne w(B_j)$, so the recurrence
\eqref{eq:tropical-recurrence} is linear near the seed coordinates of $w$,
and by Theorem~\ref{thm:main}(b) a neighbourhood of $w$ in
$\Trop^+\Gr(k,n)$ is a $D$-dimensional linear piece on which every short
relation keeps its strict choice.  So every strict cone is
full-dimensional.  Finally, membership in $\Trop^+\Gr(k,n)$ depends only on
the sets $M_w(F)$, so $\Sigma^+_{k,n}$ is a subfan of a complete fan: the
closure of each cone is a union of cones, and a cone that meets the closure
of another is one of its faces.  By density the closures of the finitely
many strict cones cover $\Trop^+\Gr(k,n)$, so every cone is a face of a
strict cone, and a cone that is not strict is a proper face and not
maximal.  A strict cone has dimension $D$, and $\Trop^+\Gr(k,n)$ is
homeomorphic to $\RR^D$, so a strict cone is not a proper face of any cone.
\end{proof}

\section{The \texorpdfstring{$\Gr(3,7)$}{Gr(3,7)} case}\label{sec:gr37}

This section gives one example of Theorem~\ref{thm:main} and of
Corollary~\ref{cor:separation}.  The exact computations that test the
implementation of Theorem~\ref{thm:main} are calibration checks, not the
source of its uniformity; they are listed in Appendix~\ref{sec:replay}.

For $\Gr(3,7)$ one has $N=35$, $D=13$ and $N-D=22$.  Modulo lineality,
$\Trop^+\Gr(3,7)$ has $693$ maximal cones
\citep[Proposition~7.1]{SpeyerWilliams2005}, and there are exactly $693$
strict signatures (Appendix~\ref{sec:replay}).  Distinct strict signatures
differ on some short relation, so by Corollary~\ref{cor:separation} their
Laurent initial ideals differ.  By Proposition~\ref{prop:lattice} these
ideals are the lattice ideals $I_{L_\sigma}$, and a lattice ideal determines
its lattice, so the $693$ strict lattices $L_\sigma\subset\ZZ^{35}$ are
pairwise distinct; an exhaustive computation of them agrees.  The same
holds for the strict cones of every $\Gr(k,n)$, which are full-dimensional
by Corollary~\ref{cor:strict-torus}, so that
Proposition~\ref{prop:lattice} applies.  The separation is a
statement about Laurent initial ideals and the fan $\Sigma^+_{k,n}$; the
unsaturated affine initial ideals are finer
(Section~\ref{sec:algorithm}).

\begin{example}[One $\Gr(3,7)$ strict basis]\label{ex:n7}
One strict signature begins with
\[
 p_{125}p_{134}-p_{124}p_{135},\qquad
 p_{126}p_{134}-p_{124}p_{136},\qquad
 p_{127}p_{134}-p_{124}p_{137}.
\]
The fixed compiler selects 22 exchanges.  Their exponent rows contain a unit
$22\times22$ triangular minor and generate the same lattice as all 105
short-relation initials.  A monomial change of coordinates reduces
Laurent normal form to setting $z_1=\cdots=z_{22}=1$ and keeping 13 free
Laurent coordinates.
\end{example}

\section{Algorithmic consequences}\label{sec:algorithm}

The theorem gives two exact interfaces.

\paragraph{Arbitrary weights.}
Evaluate the $N-D$ signed comparisons in
\eqref{eq:fixed-positive-generators}.  If any fails, the weight is not in
$\Trop^+\Gr(k,n)$.  If all pass, the weight is in $\Trop^+\Gr(k,n)$, the
same comparisons return the binomial and trinomial initials, and
Theorem~\ref{thm:main} says that these generate the full Laurent initial
ideal.  No omitted three-term relation needs to be checked.

\paragraph{Weights known to be positive.}
If membership in $\Trop^+\Gr(k,n)$ is known in advance, for example from a
positive parametrization, evaluate only the $N-D$ fixed exchanges.  Boundary
ties return trinomials; no generic perturbation or Gr\"obner fallback is
needed.

Proposition~\ref{prop:compiler} also removes the need to search the mutation
graph for a covering sequence of moves: the compiler visits no cluster, and its
cost is the operation count $O(k(N+R))$ proved there.  For $\Gr(3,7)$ the $13$
seed variables determine the remaining $22$ Pl\"ucker variables in $22$
successive exchanges.  The same exchange order works for every positive
tropical weight, including those on cone boundaries, where a fixed initial
form can keep all three terms.  By Corollary~\ref{cor:separation}, the same
comparisons also decide whether two positive weights have the same Laurent
initial ideal.

The fixed list needs no precomputed Gr\"obner fan, and it returns a Laurent
initial presentation.  A tie pattern of the three-term relations identifies
the Laurent initial ideal (Corollary~\ref{cor:separation}) but need not
identify a cone of the finer affine Gr\"obner fan, which records the
unsaturated initial ideals.  At $\Gr(3,6)$ the positive
part of the Gr\"obner fan has $52$ maximal cones, while the three-term tie
patterns give $48$ \citep[Proposition~6.1]{SpeyerWilliams2005}: the
Gr\"obner fan subdivides each of two bipyramids into three cones.

\section{A signed closure criterion}\label{sec:signed}

This section carries the closure construction of
Proposition~\ref{prop:compiler} beyond the positive chirotope.  Nothing
earlier in the paper depends on it.  Proposition~\ref{prop:signed-candidate}
concerns signed tropical supports, and Theorem~\ref{thm:signed-laurent}
carries the Laurent initial-ideal statement of Theorem~\ref{thm:main} to
the same supports.  The finite census that applies the criterion, exact
checks of Theorem~\ref{thm:signed-laurent}, and the comparison of
orthant-chart forms with canonical forms, which is proved only in outline,
are in Appendix~\ref{sec:signed-extension}.

Let $\chi$ be a uniform realizable rank-$k$ chirotope on $[n]$.  The
chirotropical Dressian $\Dr^\chi(k,n)$, cut out by the signed three-term
tropical Pl\"ucker relations, and the chirotropical Grassmannian
$\Trop^\chi G(k,n)$, cut out by the signed tropical hypersurfaces of all
polynomials in the Pl\"ucker ideal, were introduced by
\citet{CachazoEarlyZhang2023}; we follow the formulation of
\citet[Definitions~2.3 and~2.4]{AntoliniEarly2024}.  In rank three,
\citet[Conjecture~13.6]{CachazoEarlyZhang2023} conjecture that
$\Trop^\chi G(3,n)=\Dr^\chi(3,n)$ for every $n$.
\citet[Theorem~1.1]{AntoliniEarly2024} prove this for $n=6,7,8$.  They also
show that the two differ for a rank-four chirotope on eight elements, and
they record the rank-three question as open \citep[Section~8]{AntoliniEarly2024}.
\citet[Definition~13.3]{CachazoEarlyZhang2023} define $\Trop^\chi G(k,n)$
instead as $\Dr^\chi(k,n)\cap\Trop G(k,n)$.  Every signed tropical
hypersurface lies in the ordinary one, so the set of Antolini--Early lies in
that of Cachazo--Early--Zhang, which lies in $\Dr^\chi(k,n)$; an equality
with $\Dr^\chi(k,n)$ in the first formulation therefore implies it in the
second.

Say that $\chi$ satisfies the sign condition of a short Pl\"ucker relation
when, after substituting the signs of $\chi$, its three terms do not all
have the same sign.  A uniform realizable chirotope satisfies every such
condition.  Put $q_I=\chi_Ip_I$.  After multiplication by a sign, each
short Pl\"ucker relation then takes the form
\[
 q_Xq_U=q_Aq_B+q_Cq_E.
\]
Call the uniquely signed monomial $q_Xq_U$ the \emph{big term} and
$\{X,U\}$ its \emph{big pair}.  A rule releases either factor of the big
term when the other five coordinates are known.  A $D$-element seed is
\emph{good} when its monotone closure under all such rules contains every
Pl\"ucker coordinate.  Reorientation leaves each big pair unchanged, and
relabeling transports the rules.  For the positive chirotope the big pair
is the crossing pair, and the rules are those of
Proposition~\ref{prop:compiler}.

\begin{proposition}[Signed reconstruction]
\label{prop:signed-candidate}
If $S$ is a good seed, coordinate restriction identifies the signed
nonzero affine cone with $\RR_{>0}^{D}$ by a birational map restricting to a
diffeomorphism.  The first-release identities give a chronological
subtraction-free inverse.  Every rational vector in $\Dr^\chi(k,n)$ has
an explicit real Puiseux lift with leading signs $\chi$; for arbitrary
real vectors the same construction works over the real Hahn field.
Consequently
\[
 \Dr^\chi(k,n)=\Trop^\chi G(k,n),
\]
and restriction to $S$ is a piecewise integral-linear homeomorphism onto
$\RR^S$.
\end{proposition}

\begin{proof}
The function field of the affine cone has transcendence degree $D$.
The chronological relations express every coordinate rationally in the
$D$ seed coordinates, so those coordinates are algebraically independent.
The recursive rational functions therefore satisfy every sign-twisted
Pl\"ucker-ideal identity, not merely the selected short relations.
On the positive orthant, every numerator and denominator in the recursion
is positive.  Thus the rational inverse is defined everywhere on that
orthant and lands in the desired sign chamber.  Restriction is its inverse
because the same relations hold at every point of the chamber.

For a signed tropical vector $w$, each release satisfies
\[
 w_X=\min\{w_A+w_B,w_C+w_E\}-w_U.
\]
Hence all coordinates are determined by the restriction of $w$ to $S$.
Set the seed values to $t^{w_s}$ and apply the rational recursion.  Positive
leading coefficients prevent cancellation, so the resulting point has
exactly the prescribed valuations and signs.  Ordinary real Puiseux series
suffice for rational weights; the real Hahn field $\RR((t^{\RR}))$ handles
arbitrary real weights.  In any polynomial vanishing at this point,
minimum-valuation terms cannot all have the same adjusted sign.  This gives
membership in every signed tropical hypersurface of the Pl\"ucker ideal.
The reverse containment follows from the short relations.  Conversely,
every real seed-weight vector lifts by this recursion, which gives the
claimed coverage and the piecewise integral-linear inverse.
\end{proof}

The construction is equivariant for positive column scaling.  The seed
multidegrees have rank $n$, since all Pl\"ucker coordinates are recovered
equivariantly and their scaling action has rank $n$.  The invariant
character lattice is saturated.  A basis for it gives a rational quotient
chart whose positive part is $\RR_{>0}^{D-n}$.  Thus the construction
also supplies the birational positive-orthant hypothesis of
\citet[Conjecture~6.2]{AntoliniEarly2024}, for this sufficient condition.
It does not settle that conjecture for arbitrary birational positive charts.

Positive-case reconstruction is already present in
\citet[Theorem~3.9 and its proof]{SpeyerWilliamsPositiveDressian2020}
and \citet[Theorems~7.3 and~9.2]{ArkaniHamedLamSpradlin2021}.
\citet[Section~13.1, following Question~13.8]{CachazoEarlyZhang2023}
already identify the extension of that method to other chirotopal
components, through surjectively positive parametrizations, as a natural
strategy toward their conjecture, and observe that suitable
parametrizations are not evident.  The good-seed hypothesis here supplies a
sufficient coordinate criterion for carrying out this strategy; the
strategy itself is theirs.

\paragraph{Laurent initial ideals.}
A good seed also gives the scheme-theoretic conclusions of
Theorem~\ref{thm:main}(c)--(f) on the signed support.  The ring $S$ is also
the Laurent polynomial ring in the $q_I$, and passing from $p$ to $q$
multiplies each monomial by a sign without changing its weight, so initial
forms and initial ideals may be computed in the coordinates $q$.  Fix a good
seed $\cW$ and a deterministic order of the rules.  Order the coordinates
outside $\cW$ by first release as $x_1,\dots,x_{N-D}$, and let
\[
 F_j=x_ju_j-A_j-B_j
\]
be the relation, normalized as above, whose rule first releases $x_j$: its
big term is $x_ju_j$, and $A_j,B_j$ are its other two monomials.  Write
$\cE^\chi=\{F_1,\dots,F_{N-D}\}$.  Each $F_j$ is, up to sign, a short
Pl\"ucker relation, so $\cE^\chi\subset I_{k,n}S$.

\begin{theorem}[Signed Laurent initial ideals]\label{thm:signed-laurent}
Let $\chi$ be a uniform realizable rank-$k$ chirotope with a good seed
$\cW$, and let $w\in\Dr^\chi(k,n)$.  Then:
\begin{enumerate}[label=(\alph*)]
\item every $\inw_w(F_j)$ is $x_ju_j-A_j$, $x_ju_j-B_j$ or
  $x_ju_j-A_j-B_j$;
\item $\inw_w(I_{k,n}S)=\big\langle\inw_w(F):F\in\cE^\chi\big\rangle$;
\item the quotient in (b) is an iterated localization of the Laurent
  polynomial ring in the $D$ variables of $\cW$, and the $N-D$ initial
  forms, in order, are a regular sequence.
\end{enumerate}
At $w=0$ this gives $I_{k,n}S=\langle\cE^\chi\rangle$.
\end{theorem}

\begin{proof}
The rule that first releases $x_j$ requires the other five coordinates of
its relation to be known.  So every variable of $u_j$, $A_j$ and $B_j$ lies
in $\cW$ or in $\{x_1,\dots,x_{j-1}\}$, as in Lemma~\ref{lem:chronology}.

(a) In the coordinates $q$, the big term is the only term of $F_j$ with its
sign.  In the minimum convention, $w\in\Dr^\chi(k,n)$ means that in every
short relation the least weight of a term is attained by terms of both
signs.  For $F_j$ this says $w(x_j)+w(u_j)=\min\{w(A_j),w(B_j)\}$, which
gives the three cases.

(c) Write $\inw_w(F_j)=x_ju_j-f_j$ with $f_j$ equal to $A_j$, $B_j$ or
$A_j+B_j$, and put $J_w=\langle\inw_w(F_j):1\le j\le N-D\rangle$.  The proof
of Proposition~\ref{prop:localization} applies word for word, with $\cW$ in
place of $\cW_0$.  Chronology puts $u_j$ and $f_j$ in the ring of the
earlier stages, with $u_j$ a unit.  Setting every seed variable to $1$ keeps
every value positive, since each step divides a positive monomial, or a sum
of two, by a positive monomial; so no $f_j$ is zero.

(b) Put $K_w=\inw_w(I_{k,n}S)\supseteq J_w$.  The argument for
\eqref{eq:dimension-preservation} uses only that $I_{k,n}$ is homogeneous,
that $S/I_{k,n}S$ is a domain of dimension $D$, and that $K_w$ is proper; it
then gives $\dim S/K_w=D$.  The squeeze at the end of the proof of
Theorem~\ref{thm:main} then gives $J_w=K_w$, since a nonzero ideal of the
$D$-dimensional domain $S/J_w$ would lower the dimension.  It remains to show that
$K_w$ is proper.  At $w=0$, $K_0=I_{k,n}S$ is proper, which proves
$I_{k,n}S=\langle\cE^\chi\rangle$.  For general $w$, work over the real
Hahn field $\RR((t^{\RR}))$ as in Proposition~\ref{prop:signed-candidate}:
set $q_I(t)=t^{w_I}$ for $I\in\cW$ and, chronologically,
$x_j(t)=(A_j(t)+B_j(t))/u_j(t)$.  Every coordinate is nonzero with a
positive leading coefficient $c_I$, and by (a) and induction it has
valuation $w_I$.  The point satisfies every $F_j$, so by the case $w=0$ it
is a zero of $I_{k,n}S$.  If $f\in I_{k,n}S$ has least $w$-weight $m$ on
its terms, the coefficient of $t^m$ in $f(q(t))=0$ is $\inw_w(f)(c)$.  So
every element of $K_w$ vanishes at the point $c$ of the torus, and $K_w$ is
proper.
\end{proof}

\begin{corollary}\label{cor:signed-ci}
Under the hypotheses of Theorem~\ref{thm:signed-laurent}, for every
$w\in\Trop^\chi G(k,n)$ the Laurent initial degeneration
$\Spec(S/\inw_w(I_{k,n}S))$ is a smooth geometrically integral complete
intersection of dimension $D$ in the Pl\"ucker torus.  If every
$\inw_w(F_j)$ is a binomial, it is a connected $D$-dimensional subtorus in the $q$-coordinates and a translate of that subtorus by $\chi$ in the original $p$-coordinates.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:signed-candidate},
$\Trop^\chi G(k,n)=\Dr^\chi(k,n)$, so Theorem~\ref{thm:signed-laurent}
applies.  Its part (c) gives the first statement, as in
Proposition~\ref{prop:localization}.  For the second, chronology makes the
exponent rows triangular with diagonal entries $\pm1$ in the columns
$x_1,\dots,x_{N-D}$, and the proof of Theorem~\ref{thm:main}(f) applies in the $q$-coordinates. Returning to $p_I=\chi_I q_I$ translates this subgroup by $\chi$.
\end{proof}

The proof of Corollary~\ref{cor:separation} uses only
Theorem~\ref{thm:main}(c), properness of the Laurent initial ideals, and the
fact that the minimum-term set of every short relation has at least two
members.  On $\Dr^\chi(k,n)$ these are supplied by
Theorem~\ref{thm:signed-laurent}(b), its proof, and the definition of
$\Dr^\chi(k,n)$.  So for a chirotope with a good seed and
$w,v\in\Dr^\chi(k,n)$, equal minimum-term sets on $\cE^\chi$, equal Laurent
initial ideals, and equal minimum-term sets on all short relations are
again equivalent.

The census of Appendix~\ref{sec:signed-extension} finds good seeds for $3$,
$8$, $73$ and $1{,}271$ rank-three classes on six, seven, eight and nine
elements, and Corollary~\ref{cor:signed-ci} applies to each of them.  For
$n\le8$ smoothness of every initial degeneration is already known, since
$\Gr_0(3,n)$ is sch\"on \citep{Corey2021,CoreyLuber2023}; what is new there
is the fixed list of generators.  The theorem says nothing about classes
without a good seed, about the coordinate boundary, or about equality of
fans.

\section{Related work}\label{sec:related}

Section~\ref{sec:introduction} lists the results this paper builds on.  Two
of them are close in method: the proof of the positive Dressian equality by
\citet{SpeyerWilliamsPositiveDressian2020} already uses a Pl\"ucker cluster
and three-term mutation, and the chart of
\citet{ArkaniHamedLamSpradlin2021} is proved by iterated three-term
substitution.  Subtraction-free recovery of minors from chamber
minors by local determinantal moves goes back to Fomin and Zelevinsky
\citep[Theorem~17]{FominZelevinsky2000}.  The direct closure compiler is a
constructive consequence in this neighborhood; we do not claim a new cluster
chart or an optimal compiler.

The weak thin Schubert cell results of
\citet{BakerHuhKimKummerLorscheid2025} are close prior art on the sufficiency
of three-term relations.  Their field-valued comparison is set-theoretic, and
the canonical bijection they obtain is in general not an isomorphism of the
underlying algebraic structures.  Theorem~\ref{thm:main} is narrower in
support but scheme-theoretic there: for positive Grassmannian weights over
$\QQ$, an explicit fixed subset of initial square moves generates the full
Laurent initial ideal, with every Pl\"ucker coordinate inverted, and presents
a smooth domain.  Likewise, the
irredundant subfamily of the positive-tropical generators of
\citet{BrandenburgLohoSinn2024} extracted by Theorem~\ref{thm:main}(a) is a
signed support statement, distinct from an ordinary tropical basis, while
the weight-Gr\"obner property of the same subfamily controls the full
Laurent initial ideal.

\citet{Bossinger2022} relates seed valuations, Khovanskii bases, totally
positive tropical subfans and Gr\"obner toric degenerations; this is the
closest neighbor to the strict subtorus case; the earlier seed-associated
toric degenerations are recalled in Section~\ref{sec:introduction}.  General binomial and
lattice-ideal theory is due to \citet{EisenbudSturmfels1996}; prime cones,
matching fields, valuations and cluster toric degenerations provide further
context \citep{MohammadiShaw2020,BossingerMohammadiNajeraChavez2020,Zaffalon2024}.

Small-case sch\"onness is stronger in a different direction:
\citet{Corey2021} proves $\Gr_0(3,7)$ sch\"on and records the known cases
$\Gr_0(2,n)$ and $\Gr_0(3,6)$, and \citet{CoreyLuber2023} prove $\Gr_0(3,8)$
sch\"on.  Theorem~\ref{thm:main} is uniform in $(k,n)$ but only on the positive
tropical support; it does not assert sch\"onness on the full
tropicalization.  Finite fan computations include \citet{SpeyerWilliams2005},
whose Propositions~6.1 and~7.1 give the $48$ and $693$ maximal cones of the
positive parts of $\Gr(3,6)$ and $\Gr(3,7)$,
\citet{HerrmannJensenJoswigSturmfels2009}, and
\citet{BendleBoehmRenSchroeter2024}, who compute the positive part of
$\Gr(3,8)$.  The finer positive affine Gr\"obner fan, its non-prime ideals
and its relation to cluster fans are studied by
\citet{BossingerDrummondGlew2023}; those affine ideals can change while their
Laurent saturations stay fixed.

The ladder comparison uses the integral noncrossing duality and path formulas
of \citet{EarlyLamNoncrossing2026}.  Their scaffold geometry
\citep{EarlyLamScaffolds2026} is a useful guide but is not needed by the
proofs or the fixed-list query.

For the signed extension, the chirotropical Dressian and Grassmannian, their
conjectured equality in rank three, and the class data on up to nine
elements are due to \citet{CachazoEarlyZhang2023}.  \citet{AntoliniEarly2024}
prove that equality for $n\le 8$, give a rank-four counterexample, and state
the birational-chart conjecture whose hypothesis a good seed supplies.  The
order types are those of \citet{AichholzerAurenhammerKrasser2002}.
Section~\ref{sec:signed} follows the parametrization strategy that
\citet[Section~13.1]{CachazoEarlyZhang2023} identify, with a coordinate
criterion for when it applies.  \citet[Theorem~A]{KuhrsLisitsyn2026} show
that for $6\le n\le 9$ the closures of the strata of uniform rank-three
oriented matroids are the regions of a positive arrangement on $\Gr(3,n)$.
They work with orthant coordinates locally at the corners of a
compactification \citep[Lemma~4.5 and Proposition~4.8]{KuhrsLisitsyn2026},
and for seven points their computation of the real combinatorial rank rests
on the equality $\Dr^\chi(3,7)=\Trop^\chi G(3,7)$ of
\citet[Theorem~1.1]{AntoliniEarly2024}
\citep[Proposition~4.8 and Theorem~4.6]{KuhrsLisitsyn2026}.  Their class
counts for six and seven points agree with ours.  They give no global
orthant chart of a chirotope stratum.  Their Remark~4.11 identifies the
integrands of Cachazo, Early and Zhang with canonical forms for
$6\le n\le 8$; Proposition~\ref{prop:orthant-canonical} adds, for six and
seven points, the identification of each good seed's orthant-chart form with
the canonical form.

We know of no earlier statement combining the fixed list, the whole positive
support and the scheme-theoretic Laurent initial ideal.  This describes the
literature we have checked, not a claim of priority, and we would welcome
pointers, especially from the literatures on Khovanskii and SAGBI bases and
on sch\"on compactifications.

\appendix

\section{Implementation checks}\label{sec:replay}

The proof of Theorem~\ref{thm:main} is uniform: it uses no fan census, Smith
normal form or Gr\"obner computation.  Exact computations test its
implementation.  They are calibration checks, not the source of uniformity.
\begin{itemize}
\item \emph{Compiler.}  Twelve cases up to $\Gr(6,12)$ give $73{,}290$ short
  relations and $146{,}580$ oriented rules, each processed exactly once, and
  $2{,}413$ retained chronological exchanges; no cluster is constructed.  A
  separately written implementation rebuilds the same released variables and
  retained equations.
\item \emph{Strict cones.}  In twelve cases with $k=2,3,4,5$: nine walks with
  arbitrary strict choices, six complement transports, sixteen comparisons
  with the ladder charts of Theorem~\ref{thm:ladder} up to $\Gr(4,9)$, and two
  comparisons with saturations computed in Singular.
\item \emph{Boundary weights.}  In cases from $\Gr(2,5)$ to $\Gr(4,9)$,
  $7{,}277$ exact candidate weights yield $6{,}935$ positive boundary weights,
  including the origin, mixed binomial and trinomial profiles, and
  all-trinomial profiles.  Twenty-six selected boundary weights and sixteen
  complement transports of them pass every check, and at six of them the full
  weighted initial ideal, computed independently with Gfan \citep{JensenGfan2011} and Singular,
  equals the saturated ideal of the fixed initials.
\item \emph{Part (a).}  In seven cases from $\Gr(2,5)$ to $\Gr(4,9)$, all $417$
  sampled seed-chart weights satisfy every one of the $149{,}625$ omitted
  three-term relations, each of the $239$ fixed equations has an explicit
  deletion witness, and $21$ lineality-equivariance checks pass.
\item \emph{Corollaries~\ref{cor:separation} and~\ref{cor:minimum}.}  A
  search of the seed chart finds $5$, $14$, $42$, $48$ and $693$ strict
  signatures for $\Gr(2,5)$, $\Gr(2,6)$, $\Gr(2,7)$, $\Gr(3,6)$ and
  $\Gr(3,7)$, each with an exact witness weight and with pairwise distinct
  character matrices.  The counts are exact: the search branches on the
  strict sides of the short relations in turn, and every branch it does not
  take is certified empty by nonnegative rational multipliers under which
  its strict inequalities sum exactly to zero (Gordan's theorem); there are
  $61{,}572$ such certificates at $\Gr(3,7)$.  The witnesses, the
  certificates and a checking script accompany the census data
  (Appendix~\ref{sec:signed-extension}).  In nine cases from $\Gr(2,4)$ to $\Gr(4,8)$, for
  $80{,}288$ ordered pairs of sampled positive weights and every short
  relation $F$, $\inw_v(F)$ vanishes on the variety of the fixed initials
  at $w$ exactly when $M_v(F)=M_w(F)$; the same holds for the eleven
  chirotope classes with a good seed on six and seven elements.  At
  $\Gr(2,5)$, $\Gr(2,6)$ and $\Gr(3,6)$, saturations computed in Macaulay2
  without using the theorem give equal Laurent initial ideals at $28$
  weights each exactly when the patterns agree.  In $13$ cases up to
  $\Gr(4,9)$ and $\Gr(3,10)$ the weight $w^0$ is strict on every short
  relation, and the local equations have rank $N-D$.
\end{itemize}

The code of these calibration checks is not distributed with this version;
it is available from the author on request.

\subsection{Chronological moves and connectivity of nonnegative fibers}
\label{sec:markov-comparator}

At a strict weight $w$ the fixed binomials give a lattice basis of $L_\sigma$
(Proposition~\ref{prop:lattice}).  A lattice basis need not connect the
nonnegative fibers $(u+L_\sigma)\cap\ZZ_{\ge0}^N$; a Markov basis does.  A
finite comparison asked whether the moves the chronological basis lacks for
this purpose are the information lost when the affine initial ideal
$J=\inw_w(I_{k,n})$ is replaced by its Laurent saturation
\[
 K=J:\Bigl(\textstyle\prod_I p_I\Bigr)^\infty.
\]
It covered $76$ strict positive weights: one each on $\Gr(2,5)$, $\Gr(2,6)$,
$\Gr(2,7)$, $\Gr(3,6)$ and $\Gr(3,7)$; one in each strict cone of $\Gr(2,5)$,
$\Gr(2,6)$ and $\Gr(2,7)$ ($5$, $14$ and $42$ weights); and ten weights on
$\Gr(3,7)$ at which $J\ne K$.  The answer is no.  In degree two, the sum over nonempty degree-two fibers of the number of components under $J$ minus one per fiber equals $\dim_\QQ K_2-\dim_\QQ J_2$ in
all $76$ cases; it is $1$--$3$ at the ten $\Gr(3,7)$ weights, where the
chronological basis lacks $119$--$121$ Markov moves, and it is $0$ at the
other $66$ weights, where the chronological basis still lacks $2$--$118$.  One
containment holds in all $76$ cases: every Markov move that $J$ misses is
also missed by the chronological basis, as it must be, since the
chronological binomials lie in $J$.  Most of the gap is the general
difference between a lattice basis and a Markov basis, not a feature of the
chronological choice.  For two of the ten $\Gr(3,7)$ weights the complete
Graver basis of the lattice was computed; each has $52{,}262$ elements, of
degrees $2$ to $9$.  None of this changes Theorem~\ref{thm:main} or gives a
canonical meaning to an individual missing move.

\section{The signed census}\label{sec:signed-extension}

This appendix applies the criterion of Section~\ref{sec:signed} to the
uniform realizable rank-three chirotopes on six to nine elements, records
exact checks of Theorem~\ref{thm:signed-laurent}, and compares orthant-chart
forms with canonical forms.  Its evidence differs from
that of Theorem~\ref{thm:main}.  The class counts, good seeds and exclusions
are exact finite computations, rechecked by separately written
implementations.  The equalities at
nine elements follow from these finite data and
Proposition~\ref{prop:signed-candidate}.  Proposition~\ref{prop:orthant-canonical}
is proved only in outline.  The data accompany the paper; the files are
listed at the end of this appendix.

\paragraph{Never-releasable coordinates.}
Call a coordinate \emph{never releasable} if it lies in no big pair.  Such
a coordinate is never the target of a rule, so every good seed contains all
of them.  Consequently, more than $D$ never-releasable coordinates exclude a
good seed.

\begin{lemma}[Single-flip criterion]\label{lem:single-flip}
Let $\chi\in\{\pm1\}^{\binom{[n]}{k}}$ satisfy the sign condition of every
short Pl\"ucker relation.  For a $k$-subset $B$, let $\chi^{(B)}$ differ from
$\chi$ only in the sign of the $B$-coordinate.  Then $B$ is never releasable
if and only if $\chi^{(B)}$ also satisfies every such sign condition.
\end{lemma}

\begin{proof}
The six coordinates of a short relation are distinct.  Changing the sign of
a factor of the big term makes all three terms agree in sign, which
violates that relation's condition.  Changing the sign of a factor of
either other term leaves both signs present.  Relations not involving $B$
are unchanged.
\end{proof}

Lemma~\ref{lem:single-flip} is elementary.  Reading these sign flips as
mutations of the oriented matroid, and mutations as simplicial cells of the
dual arrangement, would need further imported results; nothing below uses
that reading.

\paragraph{Finite scope of the criterion.}
Exact reduction of the order-type data
\citep{AichholzerAurenhammerKrasser2002} gives $4$, $11$, $135$, and $4381$
reorientation-and-relabeling classes for $n=6,7,8,9$, in agreement with
\citet[Section~6.1]{CachazoEarlyZhang2023}.  For each $n$, an independent
reduction by projective cyclic intersection orders reproduces the complete
partition.  Each class is represented by its first record in that database,
and the chirotope of a record with points $a_1,\dots,a_n\in\ZZ^2$ is
$\chi_{ijk}=\operatorname{sign}\det(\hat a_i,\hat a_j,\hat a_k)$ for
$i<j<k$, where $\hat a=(1,a)\in\ZZ^3$.  Two chirotopes lie in one class when
they differ by a relabeling of $[n]$ and a reorientation
$\chi_{ijk}\mapsto\varepsilon_i\varepsilon_j\varepsilon_k\chi_{ijk}$ with
$\varepsilon\in\{\pm1\}^n$; in rank three the global sign change is such a
reorientation.  Since reorientation leaves big pairs unchanged and
relabeling transports them, whether a class has a good seed does not depend
on the representative.  For the four six-line arrangement types
$0,\mathrm I,\mathrm{II},\mathrm{III}$ of
\citet[Table~1]{CachazoEarlyZhang2023}, exhaustive enumeration gives,
respectively, $34,42,24,0$ good seeds among the $\binom{20}{10}$
possibilities.  These correspond to Antolini--Early types $4,3,2,1$.
The zero count shows that the condition is not necessary for the signed
equality, which holds for type $\mathrm{III}$ by
\citet[Theorem~1.1]{AntoliniEarly2024}.

For seven, eight, and nine elements every class is decided:
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
$(k,n)$ & Classes & A good seed found & Exactly excluded\\
\midrule
$(3,7)$ & 11 & 8 & 3\\
$(3,8)$ & 135 & 73 & 62\\
$(3,9)$ & 4381 & 1271 & 3110\\
\bottomrule
\end{tabular}
\end{center}
Each exclusion is exact.  Either the class has more than $D$
never-releasable coordinates, or every completion of its never-releasable
set to $D$ coordinates was enumerated and none is good.  At $(3,8)$, where
$D=16$, a first search found seeds for $57$ classes and excluded $39$, those
with $12$ to $16$ never-releasable coordinates.  The other $39$ classes,
with $9$ to $11$, were then enumerated in full, $655{,}037{,}361$
completions in all, by two separately written implementations that agree
class by class on the $7{,}878$ good seeds: $16$ classes have one and $23$
do not.  At $(3,9)$, where
$D=19$, two classes have $20$ and $21$ never-releasable coordinates.  The
other $2993$ exclusions enumerate $924{,}791{,}246{,}057$ completions in
total.  They cover every class with $15$ to $19$ never-releasable
coordinates, every class with $13$ or $14$ except the $31$ that have a
good seed, and every class with $12$ except the $287$ that have one.  The
$31$ classes, and the $34$ classes with $12$ whose seeds were found only by
enumeration, were enumerated in full: each has between $87$ and $847$ good
seeds.  The remaining $200$ classes, with $10$ or $11$ never-releasable
coordinates, were decided in a later run: $85$ have a good seed, and $115$
($1$ with $10$ and $114$ with $11$) are excluded by complete enumeration.
No threshold in the number of never-releasable coordinates is
asserted.  In the first census, every saved seed, every exclusion and every
good-seed count was rechecked by a separately written implementation.  The
later $200$ classes were decided by two separately written implementations,
which agree on every class.  The representative chirotope, never-releasable
set and outcome of every class, a good seed for every class that has one,
the number of completions enumerated for every exclusion, and separate
manifests for the first census ($1{,}186$ classes with a good seed, $2{,}995$
excluded) and the later run ($85$ and $115$) accompany the paper, with a
checking script, listed at the end of this appendix.

For $n\le 8$, equality is already known \citep[Theorem~1.1]{AntoliniEarly2024},
and the census only measures the reach of the criterion.  For $n=9$,
Proposition~\ref{prop:signed-candidate} gives
$\Dr^\chi(3,9)=\Trop^\chi G(3,9)$ for each of the $1{,}271$ classes with a good seed, the $1{,}186$ found in the
first census and the $85$ found in the later run.  These are cases of
\citet[Conjecture~13.6]{CachazoEarlyZhang2023} beyond the range of
\citet[Theorem~1.1]{AntoliniEarly2024}; the alternating class is covered by
the positive case.  This is equality of supports, not of fans.  For each of
these classes, Theorem~\ref{thm:signed-laurent} also makes the first-release
relations of its good seed a Laurent weight basis at every weight of the
support.  For the other $3{,}110$
classes an exclusion rules out good seeds, and so rules out this criterion,
but nothing more: whether $\Dr^\chi(3,9)=\Trop^\chi G(3,9)$ for those classes
remains open, and the census gives no evidence either way.

The rank-four example of \citet[Section~8]{AntoliniEarly2024}, whose
chirotropical Dressian is strictly larger than its chirotropical
Grassmannian, has twenty never-releasable coordinates, against $D=17$.  So
no good seed exists there, consistently with the strict inequality.  Its
twenty never-releasable coordinates agree with the twenty simplicial cells
listed there.

\paragraph{Non-Pl\"ucker coordinates.}
For the type-$\mathrm{III}$ representative with negative minors
$146,156,256$, consider
\[
 X=p_{145}p_{236}-p_{123}p_{456},\qquad
 Y=p_{125}p_{346}-p_{126}p_{345}.
\]
Exact rational realizations in the same chamber give all four nonzero
sign combinations, as well as $X=0$ and $Y=0$.  For example, take the first
three columns to be the identity, columns four and five to be
$(26,-21,19)^{\mathsf T}$ and $(21,-13,11)^{\mathsf T}$, and column six to be
$(2270/1133,-1,113/103)^{\mathsf T}$.  Every minor is nonzero with the
specified signs, while $X=0$ and $Y=6573/103$.
A fixed-sign extension by these two functions therefore cannot cover the
whole chamber.  An exact catalogue of $52$ three-monomial identities gives
ten good extended seeds in each of the two opposite-sign regions, but none
in either same-sign region.  This is a bounded statement about the stated
identities; other rational parametrizations remain possible.

\paragraph{Checks of Theorem~\ref{thm:signed-laurent}.}
For the three six-element and eight seven-element classes with a good seed,
the theorem was checked by exact computation in Macaulay2, with the seed
given in the data.  The weights are the origin, weights computed by the
recurrence from random integer seed values, and weights from seed values in
$\{0,1\}$ or $\{0,1,2\}$, at which some fixed initials keep all three
terms; at six elements they also include three earlier specified weights per
class.  There are $87$ weights at six elements and $56$ at seven, $85$ of
them with a three-term initial, and each satisfies every signed three-term
condition.  At each weight the weighted initial ideal of the full Pl\"ucker
ideal was computed, and each of its generators was shown to lie in the
Laurent ideal of the fixed initials: at both sizes by substituting the
chronological parametrization, and at six elements also by saturating that
ideal, which has dimension $10$ every time.  Two controls
behave as expected.  Deleting the last fixed relation at the origin leaves a
saturated ideal of dimension $11$.  At a weight from another class's support
outside $\Dr^\chi(3,6)$, some fixed initial loses its big term, and in two of
three such tests the fixed initials no longer generate.  Type
$\mathrm{III}$ has no good seed, and the theorem does not apply to it.

\paragraph{Orthant forms and canonical forms.}
\citet{KuhrsLisitsyn2026} treat the closure $\sigma$ of the stratum $S_\chi$
of a uniform rank-three chirotope as a region of a positive arrangement on
the configuration space $X(3,n)$, in the framework of
\citet{BrownDupont2025}, so $\sigma$ has a canonical form $\omega(\sigma)$.
A good seed gives a second differential form on the same space.  Let $V$ be
a saturated integral basis, with rows $v_1,\dots,v_d$ and $d=2n-8$, of the
characters of the seed torus that are trivial on column scaling.  Put
$x_j=\prod_{s\in S}q_s^{v_{j,s}}$ and
$\omega_S=\mathrm{dlog}\,x_1\wedge\dots\wedge\mathrm{dlog}\,x_d$.

\begin{proposition}[Orthant forms are canonical; outline only]
\label{prop:orthant-canonical}
Let $n\in\{6,7\}$, and let $\chi$ be one of the $11$ classes on $n$ elements
that have a good seed ($3$ for $n=6$ and $8$ for $n=7$).  For every good
seed $S$ of $\chi$, the form $\omega_S$ equals the canonical form
$\omega(\sigma)$ up to one global sign.  With $\sigma$ oriented by
$dx_1\wedge\dots\wedge dx_d$, and with the residue and boundary conventions
of \citet{BrownDupont2025}, the sign is $(-1)^{d(d+1)/2}$: it is $+1$ for
$n=6$ and $-1$ for $n=7$.
\end{proposition}

\begin{proof}[Outline of proof]
The recursion of Proposition~\ref{prop:signed-candidate} inverts seed
restriction on the nonzero cone.  Quotienting by column scaling through an
integral section of $V$ identifies $X(3,n)$ with an open subset $W$ of the
torus with coordinates $x$, and $S_\chi$ with its positive orthant.  Every
Pl\"ucker ratio becomes a quotient of positive Laurent polynomials, and
every component of the complement of $W$ is cut out by a factor of one of
them.  A smooth projective refinement of the normal fan of the Minkowski
sum of their Newton polytopes and a lattice cube gives a toric
compactification.  An embedded resolution of the remaining boundary
\citep[Theorem~3.4]{BierstoneMilman2011} is an isomorphism away from it and
yields a smooth projective compactification with simple normal crossing
boundary.  A Laurent polynomial with positive coefficients has initial
forms with positive coefficients on every face, so it does not vanish on the
nonnegative part of the toric variety.  The resolution is therefore an
isomorphism near that nonnegative part, which is the closure of $\sigma$, and
there the boundary is the toric boundary.  At a torus-fixed point the
positive polynomials have monomial initial forms, so the point is a corner of
the toric boundary only and $\sigma$ is a single orthant there.  The residue
of $\omega_S$ is the determinant of the cone's rays, and the iterated boundary
of the orthant is $(-1)^{d(d+1)/2}$ times the same determinant
\citep[Section~6.6, Proposition~6.10 and Example~6.11]{BrownDupont2025}.
Every other corner $c$ lies over a point of a torus orbit $O_\tau$ that is
not torus-fixed.  Near $c$ each character $x_j$ is a unit times a monomial in
the toric coordinates of $O_\tau$, so the valuation vector of every boundary
divisor through $c$ lies in the span of the rays of $\tau$, and the valuation
matrix of the characters has rank at most $\dim\tau<d$; the residue of $\omega_S$ at
$c$ vanishes.  Such a corner is not in the closure of $\sigma$, whose corners
are torus-fixed by the previous step, so the boundary coefficient vanishes
too.  The pair has genus zero for
$6\le n\le 9$ \citep[Proposition~3.7]{KuhrsLisitsyn2026}.  A logarithmic
top form on such a pair is determined by its corner residues
\citep[Proposition~2.17 and Corollary~2.18]{BrownDupont2025}, which gives the
equality.
\end{proof}

The finite inputs were checked exactly on all $2{,}013$ good seeds, $100$
for $n=6$ and $1{,}913$ for $n=7$.  In each of two matrix
gauges, every form has only simple poles, and they lie exactly on the
never-releasable coordinates of its class that are nonconstant in that
gauge; each never-releasable coordinate is shown to be a wall by an
explicit one-parameter family of matrices.  For the alternating class on six
elements, each of its $34$ good-seed forms agrees exactly, up to sign, with the form
given by the integrand of \citet[Eq.~(3.15)]{CachazoEarlyZhang2023b}.  By
\citet[Proposition~4.2]{KuhrsLisitsyn2026}, the corresponding lifted
regions of $\Gr(3,n)$ then have canonical forms obtained from $\omega_S$.
The $4$ classes with no good seed, one for $n=6$ and three for $n=7$, are
not covered, and nothing is claimed for $n\ge 8$.

\citet[Remark~4.11]{KuhrsLisitsyn2026} show that for $6\le n\le 8$ the
integrands of \citet{CachazoEarlyZhang2023b} equal $\pm\lambda\,\omega(\sigma)$
for a single constant $\lambda$, so for $n=6,7$ the canonical forms were
already known as these integrands.  What Proposition~\ref{prop:orthant-canonical}
adds is the identification, seed by seed, of the orthant-chart form
$\omega_S$ of every good seed with $\omega(\sigma)$, with its sign.

\paragraph{Data.}
The census of this appendix is distributed with this version of the paper
(15 December 2026) as the archive \texttt{laurent\_census\_release.zip} among
the supplementary files of its record,
\url{https://doi.org/10.5281/zenodo.25214885}, with a README that fixes the
conventions above.  The archive contains the $4{,}381$ nine-element
class representatives, each with its database record, chirotope and
never-releasable set (\texttt{classes\_n9.tsv}); the outcome of every class
in the first census and in the later run, with a good seed for each class
that has one, the number of completions enumerated for each exclusion and
the exact number of good seeds where it was counted
(\texttt{n9\_first\_run.tsv}, \texttt{n9\_later\_run.tsv}); a manifest of
totals for each run (\texttt{n9\_first\_run\_manifest.json},
\texttt{n9\_later\_run\_manifest.json}); the same data for six, seven and
eight elements (\texttt{classes\_n6\_n8.tsv}); and a checking script
(\texttt{check\_census.py}, Python~3 standard library only).  The script
checks that every class appears exactly once, recomputes every
never-releasable set from its chirotope, checks that every
listed seed is good, recounts the six-element good seeds, re-enumerates the
smaller exclusions, and checks both manifests.  It does not repeat the class
reduction or the large enumerations.  A second script
(\texttt{check\_representatives.py}) computes a canonical form of each
representative chirotope under relabeling and reorientation and checks that
the representatives are pairwise inequivalent; it does not check their
realizability or that the list of classes is complete.  The archive also contains the
strict-signature witnesses and emptiness certificates of
Appendix~\ref{sec:replay} for $\Gr(2,5)$, $\Gr(2,6)$, $\Gr(2,7)$,
$\Gr(3,6)$ and $\Gr(3,7)$
(\texttt{strict\_cells\_certificates.json.gz}) and a checker in the
standard library (\texttt{check\_strict\_cells.py}), which checks that each
of the five cases is present once, recomputes
each witness's signature exactly and verifies every certificate in
rational arithmetic, so that the counts $5$, $14$, $42$, $48$ and $693$ are
exact.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI
systems.  The proofs, text and software of this paper were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code)
working adversarially: results were reviewed in multi-model audits, each system checking work produced by the other.  The author
designed and directed the research program: the choice of problems, the
review architecture, and the cross-domain references that shaped it.
\par
Within the program, the arguments have been read independently of their
drafting, the main argument of Sections~\ref{sec:walk}--\ref{sec:proof}
more than once, and the pinpoint citations were checked against their
sources.  The main finite computations were recomputed with independently
written code, and the initial-ideal comparisons with three computer algebra
systems (Gfan, Singular and Macaulay2).  Proposition~\ref{prop:orthant-canonical}
is proved only in outline.  No external review has taken place.
\par
Parts of the argument are formalized in Lean~4 with Mathlib, as proof
candidates that are not yet publicly released.  With the cited results of
\citet{OhPostnikovSpeyer2015} (purity, square moves and mutation
connectedness) stated as named hypotheses, the formalization proves that the
closure of Proposition~\ref{prop:compiler} releases every Pl\"ucker
coordinate with exactly $N-D$ chronological releases; that these releases
generate the kernel of the map from the Laurent ring onto the algebra
generated by the maximal minors of a generic $k\times n$ matrix, with those
minors inverted; and that this algebra has Krull dimension $D$.  The
initial-ideal statements and the geometric conclusions are not formalized.
\par
The decision to circulate this document, and the judgment that the process
behind it makes the results worth a referee's time, are the author's; the
mathematics itself awaits external verification, which is exactly what this
document requests.  Accordingly, the results are offered as \emph{proof
candidates pending external review}, and no claim in this document should be
treated as established until that review has occurred.

\bibliographystyle{plainnat}
\bibliography{references}

\end{document}